\documentclass[12pt]{article}
\usepackage[letterpaper,textwidth=5.84in,textheight=8.12in,top=1.38in,headheight=16pt,headsep=22pt,footskip=32pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor}
\definecolor{ink}{HTML}{18314B}
\definecolor{accent}{HTML}{445990}
\usepackage[linkcolor=accent,citecolor=accent,urlcolor=accent,colorlinks=true]{hyperref}
\hypersetup{pdftitle={Coprimality after one loss},pdfauthor={Jaden Wong},pdfsubject={Exact counts of subsets with a common-divisor constraint}}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}

\theoremstyle{definition}

\newcommand{\lead}[1]{\par\medskip\noindent\textcolor{accent}{\textbf{#1}}\enspace}

\newcommand{\floor}[1]{\left\lfloor#1\right\rfloor}

\renewcommand{\arraystretch}{1.1}
\selectfont
\begin{document}
\thispagestyle{plain}
\noindent{\color{accent}\small\scshape Elementary number theory}\par
\vspace{.8em}
\noindent{\color{ink}\huge\bfseries Coprimality after one loss\par}
\vspace{.55em}
\noindent{\Large Exact counts of subsets with a common-divisor constraint\par}
\vspace{.9em}
\noindent Contributed by Jaden Wong \hfill {\small MSC 2020 \enspace 11A05}\par
\vspace{.6em}
{\color{accent}\hrule height 1pt}

\begin{abstract}
A subset of the first $n$ positive integers is called safe if deleting any one member leaves greatest common divisor one. We give an exact finite count using capped prime statistics, characterize a range where the prime obstruction counts add without correction, and obtain an Euler product for the limiting safe fraction at fixed subset size. Tables separate ordinary coprimality from stability under deletion.
\end{abstract}
\section{One exceptional element}
Let $S$ have $k\ge3$ distinct members of $[n]=\{1,\ldots,n\}$. Ordinary coprimality asks that $\gcd(S)=1$, as in the subset counting problem of Nathanson \cite{ref}. Write $A(n,k)$ for the number of such sets. Let $B(n,k)$ count those for which every deletion of one member leaves gcd one. These sets are safe. The remaining $A-B$ ordinary coprime sets will be called fragile.

For example $\{6,10,15\}$ is fragile. Every deletion produces a common divisor, and the three resulting divisors have different prime factors. By contrast $\{2,3,5\}$ is safe. At size three safety is pairwise coprimality. With more members there can be a repeated prime without any danger, as in $\{2,3,4,5\}$.

\begin{lem}
A set fails precisely when some prime divides at least $k-1$ of its members. Consequently it suffices to test primes $p\le n/(k-1)$.
\end{lem}
\begin{proof}
A prime dividing the gcd after deletion divides every survivor. Conversely delete the sole exception if there is one, or any element if there are none. There are only $\floor{n/p}$ multiples available, giving the cutoff.
\end{proof}
Let $d_p=\floor{n/p}$. The number of failures witnessed by prime $p$ is
\[
 F_p=\binom{d_p}k+(n-d_p)\binom{d_p}{k-1}.
\]
The two terms select zero or one exception. Use zero for binomial coefficients with too small an upper argument. In general $\binom nk-B\le\sum_p F_p$.

\section{When addition suffices}
\begin{prop}
If $n<6(k-2)$ the last inequality is equality. For $k\ge3$ equality fails at $n=6(k-2)$.
\end{prop}
\begin{proof}
Two distinct prime witnesses would have at least $k-2$ common multiples in the set. Their product is at least six. This gives the necessary lower bound on $n$. At the boundary take the first $k-2$ multiples of six and add two and three. The two primes witness failure of the same set. Counting witnesses therefore counts more than the number of failed sets.
\end{proof}
In fact the first excess is $(2k-4)(k-2)$ at that boundary. Only two and three can overlap, all $k-2$ common multiples must be used, and one additional multiple of each prime is required. There are $2(k-2)$ even numbers outside the common multiples and $k-2$ remaining multiples of three. No third prime can witness either overlap there. The same example persists for larger $n$, so the threshold gives the full range of exact addition.

\section{An exact recurrence beyond the threshold}
Fix a largest endpoint $N$ and the prime list through $N/(k-1)$. For a partial set record for each listed prime the number of members it does not divide, capped at two. Start with one empty set and all counters zero. On processing integer $x$ keep the previous state for omission. For inclusion increase the size by one and replace each coordinate by
\[
 s_p\longmapsto\min(2,s_p+\mathbf1_{\{p\nmid x\}}).
\]
Stop extending sets of size $k$. By induction on the processed integers each state counts exactly the sets with that record. Capping cannot alter either test since the counts never decrease. At size $k$ require all coordinates at least one for ordinary coprimality and all equal to two for safety. Empty lists impose no requirements.

With $q$ primes the array needs at most $(k+1)3^q$ counts. The update uses $O(Nk(q+1)3^q)$ elementary operations including the coordinate tests. The exponential dependence makes the method best suited to short prime lists. The tables track one endpoint after another in the same pass, using decreasing size order so that no integer is selected twice.

\section{Fixed size and a long interval}
For fixed $k\ge3$,
\[
 \lim_{n\to\infty}\frac{B(n,k)}{\binom nk}
 =\prod_p\left(1-p^{-k}-k(1-p^{-1})p^{1-k}\right).
\]
To prove this choose $k$ independent uniform integers first. Conditioning on distinctness gives a uniform ordered sample without replacement, and the probability of repetition is at most $\binom k2/n$. For any finite prime list the residue modulo their product approaches uniformity as the interval grows, by counting complete periods. The Chinese remainder theorem then gives independent uniform residues at those primes. The local failure probability is the probability of zero or one exception, exactly the two terms subtracted in the product.

Uniformly in $n$ the probability of any witness above $y$ in the independent sample is bounded by $k\sum_{j>y}j^{1-k}$, by choosing a possible exception and bounding the divisibility probability for the other positions. This tends to zero and justifies passage from the finite lists. Each factor is positive and the missing fractions are summable, so the limiting product is positive. For $k=3$ the factor simplifies to $1-3/p^2+2/p^3$.

\section{A finite comparison}
At $n=12,k=4$ the two possible witnesses are two and three. The first accounts for $\binom64+6\binom63=135$ failures. The second accounts for $\binom44+8\binom43=33$. Each shared failure uses both 6 and 12, one of $2,4,8,10$ and one of $3,9$. This gives eight repetitions, leaving $495-135-33+8=335$ safe sets. Ordinary coprimality excludes only the fifteen all-even sets and the single set of four multiples of three. Thus 144 of the 479 coprime sets are fragile.

The column headed excess is $\sum_p F_p-\binom nk+B$. A set with three witnesses contributes two to this column. Counting pairwise intersections without higher corrections would instead give three. The capped recurrence avoids this ambiguity.

\lead{Verification.}
The attached \texttt{anc/check.py} regenerates the numerical tables using the Python standard library. Through endpoint fifteen the program compares both counts with direct gcd tests after each possible deletion. Lean 4.19.0 checked the overlap inequality and truncation identity twice. The main arguments and numerical tables are outside the formalization. OpenAI Codex generated the mathematics, manuscript and code under the direction of contributor Jaden Wong. No human review is claimed.

\clearpage\subsection*{Subsets of size 3}
The first counts give all subsets, those of gcd one and those surviving any one deletion. The excess column measures repeated counting of failures by different primes.
\begin{center}\renewcommand{\arraystretch}{0.98}\small\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrrr}\toprule
$n$&all&gcd one&safe&fragile&excess&safe share\\\midrule
3&1&1&1&0&0&1.00000\\
4&4&4&2&2&0&0.50000\\
5&10&10&7&3&0&0.70000\\
6&20&19&8&11&2&0.40000\\
7&35&34&19&15&2&0.54286\\
8&56&52&25&27&3&0.44643\\
9&84&79&37&42&6&0.44048\\
10&120&109&42&67&12&0.35000\\
11&165&154&73&81&12&0.44242\\
12&220&196&79&117&31&0.35909\\
13&286&262&124&138&32&0.43357\\
14&364&325&138&187&44&0.37912\\
15&455&409&159&250&67&0.34945\\
16&560&493&183&310&77&0.32679\\
17&680&613&262&351&78&0.38529\\
18&816&712&277&435&131&0.33946\\
19&969&865&378&487&134&0.39009\\
20&1140&997&405&592&183&0.35526\\
21&1330&1171&454&717&229&0.34135\\
22&1540&1336&491&845&261&0.31883\\
23&1771&1567&640&927&265&0.36138\\
24&2024&1747&668&1079&370&0.33004\\
25&2300&2017&794&1223&404&0.34522\\
26&2600&2251&850&1401&448&0.32692\\
27&2925&2548&959&1589&497&0.32786\\
28&3276&2818&1016&1802&586&0.31013\\
\bottomrule\end{tabular}\end{center}
\lead{Prime range.} At the largest endpoint only the primes in $\{2,3,5,7,11,13\}$ need to be tracked. Zeros in the excess column certify exact addition of the individual obstruction counts.
\clearpage\subsection*{Subsets of size 4}
The first counts give all subsets, those of gcd one and those surviving any one deletion. The excess column measures repeated counting of failures by different primes.
\begin{center}\renewcommand{\arraystretch}{0.98}\small\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrrr}\toprule
$n$&all&gcd one&safe&fragile&excess&safe share\\\midrule
4&1&1&1&0&0&1.00000\\
5&5&5&5&0&0&1.00000\\
6&15&15&12&3&0&0.80000\\
7&35&35&31&4&0&0.88571\\
8&70&69&53&16&0&0.75714\\
9&126&125&99&26&0&0.78571\\
10&210&205&148&57&0&0.70476\\
11&330&325&257&68&0&0.77879\\
12&495&479&335&144&8&0.67677\\
13&715&699&531&168&8&0.74266\\
14&1001&965&690&275&10&0.68931\\
15&1365&1325&948&377&15&0.69451\\
16&1820&1745&1192&553&18&0.65495\\
17&2380&2305&1685&620&18&0.70798\\
18&3060&2919&1977&942&69&0.64608\\
19&3876&3735&2689&1046&70&0.69376\\
20&4845&4619&3171&1448&96&0.65449\\
21&5985&5739&3961&1778&118&0.66182\\
22&7315&6949&4651&2298&133&0.63582\\
23&8855&8489&5987&2502&134&0.67612\\
24&10626&10061&6716&3345&293&0.63203\\
25&12650&12081&8353&3728&307&0.66032\\
26&14950&14161&9539&4622&338&0.63806\\
27&17550&16705&11340&5365&396&0.64615\\
28&20475&19343&12781&6562&457&0.62422\\
29&23751&22619&15599&7020&461&0.65677\\
\bottomrule\end{tabular}\end{center}
\lead{Prime range.} At the largest endpoint only the primes in $\{2,3,5,7\}$ need to be tracked. Zeros in the excess column certify exact addition of the individual obstruction counts.
\clearpage\subsection*{Subsets of size 5}
The first counts give all subsets, those of gcd one and those surviving any one deletion. The excess column measures repeated counting of failures by different primes.
\begin{center}\renewcommand{\arraystretch}{0.98}\small\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrrr}\toprule
$n$&all&gcd one&safe&fragile&excess&safe share\\\midrule
5&1&1&1&0&0&1.00000\\
6&6&6&6&0&0&1.00000\\
7&21&21&21&0&0&1.00000\\
8&56&56&52&4&0&0.92857\\
9&126&126&121&5&0&0.96032\\
10&252&251&226&25&0&0.89683\\
11&462&461&431&30&0&0.93290\\
12&792&786&688&98&0&0.86869\\
13&1287&1281&1167&114&0&0.90676\\
14&2002&1981&1726&255&0&0.86214\\
15&3003&2981&2651&330&0&0.88278\\
16&4368&4311&3696&615&0&0.84615\\
17&6188&6131&5441&690&0&0.87928\\
18&8568&8436&7140&1296&18&0.83333\\
19&11628&11496&10059&1437&18&0.86507\\
20&15504&15246&12941&2305&21&0.83469\\
21&20349&20076&17287&2789&28&0.84953\\
22&26334&25851&21710&4141&32&0.82441\\
23&33649&33166&28659&4507&32&0.85170\\
24&42504&41656&34724&6932&148&0.81696\\
25&53130&52281&44705&7576&149&0.84143\\
26&65780&64436&53942&10494&166&0.82004\\
27&80730&79316&67131&12185&203&0.83155\\
28&98280&96151&79828&16323&224&0.81225\\
29&118755&116626&99171&17455&225&0.83509\\
30&142506&139246&114846&24400&662&0.80590\\
\bottomrule\end{tabular}\end{center}
\lead{Prime range.} At the largest endpoint only the primes in $\{2,3,5,7\}$ need to be tracked. Zeros in the excess column certify exact addition of the individual obstruction counts.
\clearpage\subsection*{Subsets of size 6}
The first counts give all subsets, those of gcd one and those surviving any one deletion. The excess column measures repeated counting of failures by different primes.
\begin{center}\renewcommand{\arraystretch}{0.98}\small\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrrr}\toprule
$n$&all&gcd one&safe&fragile&excess&safe share\\\midrule
6&1&1&1&0&0&1.00000\\
7&7&7&7&0&0&1.00000\\
8&28&28&28&0&0&1.00000\\
9&84&84&84&0&0&1.00000\\
10&210&210&205&5&0&0.97619\\
11&462&462&456&6&0&0.98701\\
12&924&923&887&36&0&0.95996\\
13&1716&1715&1673&42&0&0.97494\\
14&3003&2996&2849&147&0&0.94872\\
15&5005&4998&4820&178&0&0.96304\\
16&8008&7980&7521&459&0&0.93919\\
17&12376&12348&11832&516&0&0.95604\\
18&18564&18479&17273&1206&0&0.93046\\
19&27132&27047&25709&1338&0&0.94755\\
20&38760&38549&35945&2604&0&0.92737\\
21&54264&54047&50981&3066&0&0.93950\\
22&74613&74144&68747&5397&0&0.92138\\
23&100947&100478&94598&5880&0&0.93711\\
24&134596&133644&123276&10368&32&0.91590\\
25&177100&176148&164912&11236&32&0.93118\\
26&230230&228486&210762&17724&36&0.91544\\
27&296010&294210&273947&20263&45&0.92547\\
28&376740&373653&343258&30395&50&0.91113\\
29&475020&471933&439409&32524&50&0.92503\\
30&593775&588559&538605&49954&275&0.90709\\
31&736281&731065&677851&53214&276&0.92064\\
\bottomrule\end{tabular}\end{center}
\lead{Prime range.} At the largest endpoint only the primes in $\{2,3,5\}$ need to be tracked. Zeros in the excess column certify exact addition of the individual obstruction counts.
\clearpage\subsection*{Subsets of size 7}
The first counts give all subsets, those of gcd one and those surviving any one deletion. The excess column measures repeated counting of failures by different primes.
\begin{center}\renewcommand{\arraystretch}{0.98}\small\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrrr}\toprule
$n$&all&gcd one&safe&fragile&excess&safe share\\\midrule
7&1&1&1&0&0&1.00000\\
8&8&8&8&0&0&1.00000\\
9&36&36&36&0&0&1.00000\\
10&120&120&120&0&0&1.00000\\
11&330&330&330&0&0&1.00000\\
12&792&792&786&6&0&0.99242\\
13&1716&1716&1709&7&0&0.99592\\
14&3432&3431&3382&49&0&0.98543\\
15&6435&6434&6378&56&0&0.99114\\
16&11440&11432&11208&224&0&0.97972\\
17&19448&19440&19188&252&0&0.98663\\
18&31824&31788&31020&768&0&0.97474\\
19&50388&50352&49499&853&0&0.98236\\
20&77520&77400&75286&2114&0&0.97118\\
21&116280&116159&113751&2408&0&0.97825\\
22&170544&170213&165026&5187&0&0.96764\\
23&245157&244826&239170&5656&0&0.97558\\
24&346104&345304&333768&11536&0&0.96436\\
25&480700&479900&467412&12488&0&0.97236\\
26&657800&656076&633264&22812&0&0.96270\\
27&888030&886278&860742&25536&0&0.96927\\
28&1184040&1180572&1136934&43638&0&0.96022\\
29&1560780&1557312&1510587&46725&0&0.96784\\
30&2035800&2029245&1949996&79249&50&0.95785\\
31&2629575&2623020&2538555&84465&50&0.96539\\
32&3365856&3354296&3221577&132719&55&0.95713\\
\bottomrule\end{tabular}\end{center}
\lead{Prime range.} At the largest endpoint only the primes in $\{2,3,5\}$ need to be tracked. Zeros in the excess column certify exact addition of the individual obstruction counts.
\clearpage\subsection*{Subsets of size 8}
The first counts give all subsets, those of gcd one and those surviving any one deletion. The excess column measures repeated counting of failures by different primes.
\begin{center}\renewcommand{\arraystretch}{0.98}\small\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrrr}\toprule
$n$&all&gcd one&safe&fragile&excess&safe share\\\midrule
8&1&1&1&0&0&1.00000\\
9&9&9&9&0&0&1.00000\\
10&45&45&45&0&0&1.00000\\
11&165&165&165&0&0&1.00000\\
12&495&495&495&0&0&1.00000\\
13&1287&1287&1287&0&0&1.00000\\
14&3003&3003&2996&7&0&0.99767\\
15&6435&6435&6427&8&0&0.99876\\
16&12870&12869&12805&64&0&0.99495\\
17&24310&24309&24237&72&0&0.99700\\
18&43758&43749&43425&324&0&0.99239\\
19&75582&75573&75213&360&0&0.99512\\
20&125970&125925&124725&1200&0&0.99012\\
21&203490&203445&202111&1334&0&0.99322\\
22&319770&319605&315960&3645&0&0.98809\\
23&490314&490149&486173&3976&0&0.99155\\
24&735471&734975&725343&9632&0&0.98623\\
25&1081575&1081079&1070647&10432&0&0.98990\\
26&1562275&1560987&1538535&22452&0&0.98480\\
27&2220075&2218779&2194107&24672&0&0.98830\\
28&3108105&3105093&3056361&48732&0&0.98335\\
29&4292145&4289133&4236933&52200&0&0.98714\\
30&5852925&5846445&5747520&98925&0&0.98199\\
31&7888725&7882245&7776765&105480&0&0.98581\\
32&10518300&10505385&10319705&185680&0&0.98112\\
33&13884156&13871121&13669381&201740&0&0.98453\\
\bottomrule\end{tabular}\end{center}
\lead{Prime range.} At the largest endpoint only the primes in $\{2,3\}$ need to be tracked. Zeros in the excess column certify exact addition of the individual obstruction counts.
\clearpage\subsection*{Subsets of size 9}
The first counts give all subsets, those of gcd one and those surviving any one deletion. The excess column measures repeated counting of failures by different primes.
\begin{center}\renewcommand{\arraystretch}{0.98}\small\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrrr}\toprule
$n$&all&gcd one&safe&fragile&excess&safe share\\\midrule
9&1&1&1&0&0&1.00000\\
10&10&10&10&0&0&1.00000\\
11&55&55&55&0&0&1.00000\\
12&220&220&220&0&0&1.00000\\
13&715&715&715&0&0&1.00000\\
14&2002&2002&2002&0&0&1.00000\\
15&5005&5005&5005&0&0&1.00000\\
16&11440&11440&11432&8&0&0.99930\\
17&24310&24310&24301&9&0&0.99963\\
18&48620&48619&48538&81&0&0.99831\\
19&92378&92377&92287&90&0&0.99901\\
20&167960&167950&167500&450&0&0.99726\\
21&293930&293920&293425&495&0&0.99828\\
22&497420&497365&495550&1815&0&0.99624\\
23&817190&817135&815155&1980&0&0.99751\\
24&1307504&1307284&1301328&5956&0&0.99528\\
25&2042975&2042755&2036303&6452&0&0.99673\\
26&3124550&3123835&3107086&16749&0&0.99441\\
27&4686825&4686109&4667929&18180&0&0.99597\\
28&6906900&6904897&6862684&42213&0&0.99360\\
29&10015005&10013002&9967777&45225&0&0.99528\\
30&14307150&14302135&14204710&97425&0&0.99284\\
31&20160075&20155060&20051155&103905&0&0.99460\\
32&28048800&28037350&27830440&206910&0&0.99221\\
33&38567100&38555605&38333185&222420&0&0.99393\\
34&52451256&52426891&52009826&417065&0&0.99158\\
\bottomrule\end{tabular}\end{center}
\lead{Prime range.} At the largest endpoint only the primes in $\{2,3\}$ need to be tracked. Zeros in the excess column certify exact addition of the individual obstruction counts.
\clearpage\subsection*{Subsets of size 10}
The first counts give all subsets, those of gcd one and those surviving any one deletion. The excess column measures repeated counting of failures by different primes.
\begin{center}\renewcommand{\arraystretch}{0.98}\small\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrrr}\toprule
$n$&all&gcd one&safe&fragile&excess&safe share\\\midrule
10&1&1&1&0&0&1.00000\\
11&11&11&11&0&0&1.00000\\
12&66&66&66&0&0&1.00000\\
13&286&286&286&0&0&1.00000\\
14&1001&1001&1001&0&0&1.00000\\
15&3003&3003&3003&0&0&1.00000\\
16&8008&8008&8008&0&0&1.00000\\
17&19448&19448&19448&0&0&1.00000\\
18&43758&43758&43749&9&0&0.99979\\
19&92378&92378&92368&10&0&0.99989\\
20&184756&184755&184655&100&0&0.99945\\
21&352716&352715&352605&110&0&0.99969\\
22&646646&646635&646030&605&0&0.99905\\
23&1144066&1144055&1143395&660&0&0.99941\\
24&1961256&1961190&1958550&2640&0&0.99862\\
25&3268760&3268694&3265834&2860&0&0.99910\\
26&5311735&5311449&5302154&9295&0&0.99820\\
27&8436285&8435999&8425971&10028&0&0.99878\\
28&13123110&13122109&13094062&28047&0&0.99779\\
29&20030010&20029009&19998959&30050&0&0.99845\\
30&30045015&30042011&29966736&75275&0&0.99739\\
31&44352165&44349161&44268871&80290&0&0.99812\\
32&64512240&64504231&64320971&183260&0&0.99704\\
33&92561040&92553021&92357331&195690&0&0.99780\\
34&131128140&131108681&130694146&414535&0&0.99669\\
35&183579396&183559937&183121037&438900&0&0.99750\\
\bottomrule\end{tabular}\end{center}
\lead{Prime range.} At the largest endpoint only the primes in $\{2,3\}$ need to be tracked. Zeros in the excess column certify exact addition of the individual obstruction counts.
\clearpage\subsection*{Subsets of size 11}
The first counts give all subsets, those of gcd one and those surviving any one deletion. The excess column measures repeated counting of failures by different primes.
\begin{center}\renewcommand{\arraystretch}{0.98}\small\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrrr}\toprule
$n$&all&gcd one&safe&fragile&excess&safe share\\\midrule
11&1&1&1&0&0&1.00000\\
12&12&12&12&0&0&1.00000\\
13&78&78&78&0&0&1.00000\\
14&364&364&364&0&0&1.00000\\
15&1365&1365&1365&0&0&1.00000\\
16&4368&4368&4368&0&0&1.00000\\
17&12376&12376&12376&0&0&1.00000\\
18&31824&31824&31824&0&0&1.00000\\
19&75582&75582&75582&0&0&1.00000\\
20&167960&167960&167950&10&0&0.99994\\
21&352716&352716&352705&11&0&0.99997\\
22&705432&705431&705310&121&0&0.99983\\
23&1352078&1352077&1351945&132&0&0.99990\\
24&2496144&2496132&2495340&792&0&0.99968\\
25&4457400&4457388&4456530&858&0&0.99980\\
26&7726160&7726082&7722364&3718&0&0.99951\\
27&13037895&13037817&13033813&4004&0&0.99969\\
28&21474180&21473816&21459802&14014&0&0.99933\\
29&34597290&34596926&34581911&15015&0&0.99956\\
30&54627300&54625935&54580870&45065&0&0.99915\\
31&84672315&84670950&84622881&48069&0&0.99942\\
32&129024480&129020112&128891962&128150&0&0.99897\\
33&193536720&193532351&193395973&136378&0&0.99927\\
34&286097760&286085383&285754514&330869&0&0.99880\\
35&417225900&417213523&416863195&350328&0&0.99913\\
36&600805296&600773460&599984232&789228&0&0.99863\\
\bottomrule\end{tabular}\end{center}
\lead{Prime range.} At the largest endpoint only the primes in $\{2,3\}$ need to be tracked. Zeros in the excess column certify exact addition of the individual obstruction counts.

\end{document}